\documentclass[11pt]{article}
\usepackage[margin=1.25in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{cite}
\usepackage{enumitem}
\usepackage[pagebackref]{hyperref}%
  \hypersetup{colorlinks,citecolor=blue,linkcolor=blue,urlcolor=blue}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc}
\expandafter\def\expandafter\normalsize\expandafter{%
  \normalsize
  \setlength\abovedisplayskip{7pt}%
  \setlength\belowdisplayskip{7pt}%
  \setlength\abovedisplayshortskip{0pt}%
  \setlength\belowdisplayshortskip{7pt}%
}

\newcommand{\M}{\mathring{M}}
\newcommand{\R}{\mathbb R}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\absdetu}{\lvert\det\nolimits_{\mb u}\rvert}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\area}{\operatorname{area}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\mb}[1]{\mathbf{#1}}
\newcommand{\K}{\mathsf{K}}
\newcommand{\E}{\mathsf{E}}
\newcommand{\F}{\mathsf{F}}
\newcommand{\B}{\mathsf{B}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\SO}{\mathrm{SO}}

\newcommand{\ZArch}{\Z_{\mathrm p,3}}
\newcommand{\Z}{\mathcal{Z}}
\newcommand{\br}[1]{\langle{#1}\rangle}
\newcommand{\rms}{{\mathrm s}}
\newcommand{\rmh}{{\mathrm h}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\title{The Truncated Octahedral Conjecture}
\author{Thomas Hales and Lark Song}
\date{}
\hypersetup{
    pdftitle={The Truncated Octahedral Conjecture},
    pdfauthor={Thomas Hales and Lark Song}
}

\begin{document}
\maketitle

\begin{abstract}
Among three-dimensional parallelohedra of fixed volume, the
Archimedean truncated octahedron uniquely minimizes surface area,
affirming a conjecture of K.~Bezdek from 2006.
The inequalities for simplices, balanced frames and graphical
zonotopes used in the proof hold in arbitrary dimension.
\end{abstract}

\section{Introduction}

A \emph{parallelohedron} is a convex polyhedron that admits a
face-to-face tiling of Euclidean three-space by translations.  In
1885, Fedorov classified the three-dimensional parallelohedra
into five combinatorial types \cite{Fedorov1885}.  They are the
parallelepiped, the hexagonal prism, the rhombic dodecahedron,
the elongated dodecahedron and the truncated octahedron.
Their structure was developed further by Minkowski and Venkov
\cite{Minkowski1897,Venkov1954}.  Venkov proved, and McMullen later
proved independently, that every convex polyhedron that tiles by
translations also admits a face-to-face translative tiling
\cite{Venkov1954,McMullen1980}.  The original tiling need not
itself be face-to-face.
For an introduction to parallelohedra see \cite{Vallentin}.

For a convex body $\Z\subset\R^n$, $n\ge2$, write its isoperimetric quotient as
\[
 \iota_n(\Z):=\frac{\area(\partial\Z)}{\vol_n(\Z)^{(n-1)/n}},
\]
where $\area$ denotes $(n-1)$-dimensional boundary measure.

The Archimedean truncated octahedron is, up to scale, the Voronoi cell
of the body-centered cubic lattice.  Fix a representative $\ZArch$ of
this similarity class.  The subscript $\mathrm p$ refers to the
symmetric permutohedron, whose $n$-dimensional version
$\Z_{\mathrm p,n}$ is defined in Section~\ref{sec:graphical}.
In 2006 K.~Bezdek conjectured that $\ZArch$ minimizes the
isoperimetric quotient among three-dimensional parallelohedra
\cite[Conjecture~7.5]{Bezdek2006}.  See also
\cite[Conjecture~1]{Langi2022}.  L\'angi proved the analogous result
for mean width \cite{Langi2022}.  Jo\'os and L\'angi obtained the
sharp surface area bound for rhombic dodecahedra \cite{JoosLangi2023}.

Cesaroni and Novaga recently proved that the body-centered cubic
lattice is a strict local minimizer among three-dimensional lattice
Voronoi cells \cite{CesaroniNovaga2026}.  Voronoi conjectured that
every parallelohedron is affinely equivalent to a lattice Voronoi cell
\cite{Voronoi1908}, which is known to hold through dimension five
\cite{Garber2025}.  An affine transformation can change the isoperimetric quotient.
Thus the result for lattice Voronoi cells alone does not settle
local minimality among all parallelohedra.  Song proved local
minimality in this larger class \cite{Song2026}.  Shortly
after our preprint was posted to the arXiv, Cesaroni and Novaga
announced an independent proof of the main result,
Theorem~\ref{thm:global-main}~\cite{CesaroniNovaga-sep2026}.

The Kelvin problem asks for a partition of space into cells of equal
volume with least interface area per cell.  Kelvin proposed a tiling
obtained by deforming the faces of the Archimedean truncated
octahedron.  Weaire and Phelan found a partition with less area
\cite{Kelvin,Weaire}.  For variants with additional restrictions
on the foam, see \cite{Sullivan}.  Bezdek's conjecture restricts
the problem to translates of a single convex polyhedron.

The Archimedean truncated octahedron appeared much earlier in
comparisons of space-filling polyhedra.  Lewis compared examples
\cite{Lewis1925FurtherStudy}, and a passage in Matzke
\cite[p.~341]{Matzke1927Analysis} suggests that he regarded the
Archimedean truncated octahedron as optimal.  In 1943 Sharp asserted
its optimality for uniform equal-volume polyhedral divisions under
the additional hypothesis of equal edge lengths
\cite[p.~74]{Sharp1943Fundamentals}.
D'Arcy Thompson likewise described the Archimedean truncated
octahedron as the homogeneous space-filler enclosing a given volume
with least surface area \cite[p.~734]{Thompson1942GrowthForm}.  In
Kelvin's terminology, following Bravais, a homogeneous division has
congruent translational cells and hence, in the convex polyhedral
case, consists of parallelohedra~\cite{Kelvin1894Homogeneous}.

We prove the following theorem.  The acknowledgments describe the role
of AI in the proof.

\begin{theorem}[truncated octahedral conjecture]\label{thm:global-main}
    Every parallelohedron $\Z\subset\R^3$ satisfies
\begin{equation}\label{eq:global-main}
    \iota_3(\Z)\geq\iota_3(\ZArch) = \frac{3(1+2\sqrt3)}{4^{2/3}}.
\end{equation}
Equality holds if and only if $\Z$ is an Archimedean truncated octahedron.
\end{theorem}

\subsection*{Outline of the proof}

We treat the five Fedorov types in three groups.
For a parallelepiped or a hexagonal prism, sliding the top directly
over the base at fixed height preserves volume and can only decrease
surface area.  The polygonal isoperimetric inequality then bounds
the perimeter of the base in terms of its area.

The other three types share a bound for a weighted sum of
lengths.
For the rhombic and elongated dodecahedra we express
half the surface area as a weighted sum of edge lengths of
a tetrahedron.  The weights come from the generating segments
of the dodecahedron.
Sections~\ref{sec:simplex} and~\ref{sec:rhombic} give the resulting
bound in any dimension.

Up to translation, a parallelohedron of truncated-octahedral type
is a sum of six segments, one for each edge of a tetrahedron.
We may choose their lengths in six fixed directions and then apply
a volume-preserving linear map.  Transform each unit facet normal
by the transpose of the inverse map.  Its new length gives the
factor by which the facet area changes.  Weighting these lengths by
the original areas, one per opposite pair, gives half the new surface
area.  Section~\ref{sec:graphical} applies the same length estimate
to this sum.  Averaging over bases of normals in
Section~\ref{sec:averaging} leaves an inequality in the six weights
alone and determines the equality case.

To compare the six weights, choose three edges that connect the four
vertices of the tetrahedron.  Give each such spanning tree probability
proportional to the product of its edge weights.  Its three edges
either meet at one vertex (a star) or form a path.  Removing an
edge either isolates a vertex or
separates the vertices into two pairs.  The first kind of partition
corresponds to a pair of hexagonal facets and the second to a pair
of parallelograms.  Section~\ref{sec:three-dimensional} uses this correspondence
to reduce the six-weight inequality to a scalar comparison, proved
in Appendix~\ref{app:scalar-comparison}, and then compares the five Fedorov types.

\subsection*{Notation}

We use bold lowercase letters for Euclidean vectors.  In particular,
$\mb u_i$ are frame vectors, $\mb v_i$ are simplex vertices and
$\mb w_{ij}$ are reciprocal edges.  The vertices $\mb n_i$ of our
regular reference simplex will also give the facet normals $\mb n_b$
indexed by cuts.
The indices $i,j$ specify the endpoints of an edge, whereas the set
$I$ in $\mb c_I$ specifies the vectors forming a cofactor.
Uppercase Roman letters denote matrices, finite index sets or,
in Section~\ref{sec:averaging}, a determinant.  Uppercase sans serif
letters denote graphs or combinatorial families.
We use $\Z$ for a polyhedron or zonotope.

We write $I_m$ for the identity matrix of order $m$, $\mb e_i$ for
the $i$th coordinate vector and $\mb1$ for a column of ones.
A scalar matrix is a multiple of the identity.  A superscript $T$
denotes transpose and $\adj M$ is the adjugate of $M$.
A superscript $c$ denotes set complement.  The meaning of $|\cdot|$
is absolute value, Euclidean norm or cardinality, according to its
argument.  Lowercase Roman and Greek letters denote scalars and
functions, with $i,j,k,\ell,b,e$ also used as indices.  In particular,
$\delta_{ij}$ is the Kronecker delta, equal to one if $i=j$ and zero
otherwise.  We write $\absdetu$ for the common absolute determinant
of any $n$ vectors of a balanced frame $\mb u$.
Hats indicate rescaling and a circle denotes canonical affine position.

A \emph{zonotope} is a Minkowski sum of finitely many segments.
Its points are obtained by choosing one point on each segment and
adding the chosen points.
A \emph{zone} is a direction of generating segments.  The subscripts
$\mathrm h$ and $\mathrm s$ refer to the hexagonal and square facets
of the Archimedean truncated octahedron.

\section{Weighted lengths, simplices, and balanced frames}
\label{sec:simplex}

Throughout Sections~\ref{sec:simplex}--\ref{sec:averaging}, the dimension
is $n\ge2$.  Let $\K_{n+1}$ be the complete graph on vertex set $[n+1]=\{1,\ldots,n+1\}$,
with edge set $\E=\binom{[n+1]}2$.  Let $\T$ be the family of
spanning trees.  Each member of $\T$ is a set of edges joining all
the vertices without a cycle.  For edge
weights $\rho_e\ge0$, write
\begin{equation}\label{eq:tree-polynomial}
 \tau(\rho):=\sum_{J\in\T}\prod_{e\in J}\rho_e,
 \qquad c_n:=\frac{n}{\sqrt2}(n+1)^{1/(2n)}.
\end{equation}

\subsection{Determinant and zonotope formulas}

For vectors $\mb v_1,\ldots,\mb v_m\in\R^n$ and
$I=\{i_1<\cdots<i_{n-1}\}\subset[m]$, define the cofactor vector
$\mb c_I$ by
\begin{equation}\label{eq:cofactor-definition}
 \mb c_I\cdot\mb x
 =\det(\mb v_{i_1},\ldots,\mb v_{i_{n-1}},\mb x)
 \qquad(\mb x\in\R^n).
\end{equation}
The vector $\mb c_I$ is perpendicular to each $\mb v_i$ with $i\in I$,
since taking $\mb x=\mb v_i$ repeats a column of the determinant.
In dimension three $\mb c_I=\mb v_{i_1}\times\mb v_{i_2}$.
Reordering the columns changes at most the sign of $\mb c_I$.

If $a_i\ge0$ and $Y$ has columns $\sqrt{a_i}\mb v_i$, the Cauchy--Binet formula gives
\begin{equation}\label{eqn:cauchy-binet}
 \det(YY^T)
 =\sum_{|I|=n}\left(\prod_{i\in I}a_i\right)
                  \det(\mb v_i:i\in I)^2.
\end{equation}
Thus $\det(YY^T)$ is a sum of squared volumes, one for each
choice of $n$ columns of $Y$.  The adjugate records the analogous
data for $n-1$ columns, including the normal directions.

\begin{lemma}\label{lemma:adj}
Let $Y$ have columns $\sqrt{a_i}\mb v_i$ with $a_i\ge0$.
For each set $J$ of $n-1$ indices, form $\mb c_J$ from the
unweighted vectors $\mb v_j$ with $j\in J$.  Then
\begin{equation}\label{eq:adj}
 \adj(YY^T)=\sum_{|J|=n-1}
             \left(\prod_{j\in J}a_j\right)\mb c_J\mb c_J^T.
\end{equation}
\end{lemma}

\begin{proof}
Adjoin a column $\mb x$ to $Y$ and apply the Cauchy--Binet
formula \eqref{eqn:cauchy-binet}.  Subtracting the sum for $Y$
leaves precisely the choices of $\mb x$ and $n-1$ original
columns, indexed by $J$.  By \eqref{eq:cofactor-definition},
\[
 \det(YY^T+\mb x\mb x^T)-\det(YY^T)
 =\sum_{|J|=n-1}\left(\prod_{j\in J}a_j\right)
                       (\mb c_J\cdot\mb x)^2.
\]
Expand the first determinant on the left by multilinearity in
the columns.  The term using only columns of $YY^T$ cancels,
and terms using two or more columns of $\mb x\mb x^T$ vanish
because those columns are parallel.  Replacing just column $k$
of $YY^T$ by $x_k\mb x$ and expanding along it gives
$x_k(\adj(YY^T)\mb x)_k$.  Summing over $k$ gives
$\mb x^T\adj(YY^T)\mb x$.  The two symmetric matrices in
\eqref{eq:adj} therefore have the same quadratic form for every
$\mb x$, so they are equal.
\end{proof}

For the full-dimensional zonotope
$\Z:=\sum_{i=1}^m[-a_i\mb v_i/2,a_i\mb v_i/2]$, the standard
volume and surface-area formulas are
\begin{align}
 \vol_n(\Z)
 &=\sum_{|I|=n}\left(\prod_{i\in I}a_i\right)
                    |\det(\mb v_i:i\in I)|,
                    \label{eq:zonotope-volume}\\
 \frac12\area(\partial\Z)
 &=\sum_{|I|=n-1}\left(\prod_{k\in I}a_k\right)|\mb c_I|.
                    \label{eq:zonotope-area}
\end{align}
See \cite{Shephard1974} and \cite[Corollary~1]{JoosLangi2023}.
Here $|\mb c_I|$ is the $(n-1)$-volume of the parallelotope
spanned by the indicated vectors.

Write $M^{-T}:=(M^{-1})^T$ for the inverse transpose of an
invertible matrix $M$.  Applying $M$ to the generating vectors
$\mb v_i$ transforms their cofactor vectors by the rule
\begin{equation}\label{eq:cofactor-map}
  \mb c_I\longmapsto \det(M)M^{-T}\mb c_I .
\end{equation}
Indeed, pairing the vector on the right with $M\mb x$ gives
$\det(M)(\mb c_I\cdot\mb x)$, just the determinant in
\eqref{eq:cofactor-definition} with $M$ applied to every column.

\subsection{A bound for weighted lengths}

We bound a weighted sum of lengths in terms of the change in volume.
We shall apply the bound first to the edges of a regular simplex
and later to unit facet normals.

\begin{samepage}
\begin{lemma}[weighted lengths]\label{lem:length}
Let the nonzero vectors $\mb x_1,\ldots,\mb x_m$ span $\R^n$, let
$a_i>0$, and let $M$ be invertible.  Put
\[
 H:=\sum_{i=1}^m\frac{a_i}{|\mb x_i|}\mb x_i\mb x_i^T,
 \qquad R:=(M^TM)^{1/2}.
\]
Then
\begin{equation}\label{eq:length}
 \sum_{i=1}^m a_i|M\mb x_i|
 \ge n\bigl(|\det M|\det H\bigr)^{1/n}.
\end{equation}
Equality holds if and only if every $\mb x_i$ is an eigenvector
of $R$ and $RH$ is scalar.
\end{lemma}
\end{samepage}

\begin{proof}
Taking positive square roots in an orthonormal eigenbasis of
$M^TM$ gives a symmetric positive definite $R$ with
$\det R=|\det M|$.  We may replace $M$ by $R$, since
\[
 |M\mb x|^2=\mb x^TM^TM\mb x=\mb x^TR^2\mb x=|R\mb x|^2.
\]
The projection of $R\mb x_i$ onto the line through $\mb x_i$ has
length $\mb x_i^TR\mb x_i/|\mb x_i|$.  The Cauchy--Schwarz
inequality therefore gives
\[
 \sum_i a_i|R\mb x_i|
 \ge\sum_i a_i\frac{\mb x_i^TR\mb x_i}{|\mb x_i|}
 =\tr(RH),
\]
since $\tr(R\mb x_i\mb x_i^T)=\mb x_i^TR\mb x_i$.  All weights
are positive.  Thus equality holds exactly when each $R\mb x_i$
is a positive multiple of $\mb x_i$.

The spanning assumption gives
$\mb y^TH\mb y=\sum_i a_i(\mb y\cdot\mb x_i)^2/|\mb x_i|>0$
for $\mb y\ne0$.  By cyclicity of trace and the arithmetic--geometric
mean inequality for the eigenvalues of $R^{1/2}HR^{1/2}$,
\[
 \tr(RH)=\tr(R^{1/2}HR^{1/2})
 \ge n\bigl(\det R\det H\bigr)^{1/n}.
\]
Equality in this last step holds exactly when $R^{1/2}HR^{1/2}$
is scalar.  Conjugating by $R^{1/2}$ gives the equivalent condition
that $RH$ is scalar.
\end{proof}

\subsection{The regular reference simplex}\label{subsec:reference}

Choose the vertices $\mb n_1,\ldots,\mb n_{n+1}$ of a regular
simplex centered at the origin, scaled so that
$|\det(\mb n_1,\ldots,\mb n_n)|=1$.
By symmetry the off-diagonal inner products have a common value,
say $-a$.  Since $\sum_i\mb n_i=0$, the diagonal entries of the
Gram matrix are $na$.  The first $n$ vectors thus have Gram matrix
$a((n+1)I_n-\mb1\mb1^T)$.  Its eigenvalues are $a$ on $\R\mb1$
and $(n+1)a$ on $\mb1^\perp$.  The Gram determinant is the square
of the determinant of the columns, so $a^n(n+1)^{n-1}=1$.
Thus
\begin{equation}\label{eq:normal-gram}
 \mb n_i\cdot\mb n_j
 =(n+1)^{-(n-1)/n}\bigl((n+1)\delta_{ij}-1\bigr).
\end{equation}
To record the endpoints of each edge by its pairings with the
vertices, we scale the edges as follows.
\begin{equation}\label{eq:zone-vector}
 \mb w_{ij}:=(n+1)^{-1/n}(\mb n_i-\mb n_j),
 \qquad
 \mb n_k\cdot\mb w_{ij}=\delta_{ki}-\delta_{kj}.
\end{equation}
Both the pairing and the common length
$|\mb w_{ij}|=\sqrt2\,(n+1)^{-1/(2n)}=n/c_n$ follow from
\eqref{eq:normal-gram}.  For an edge $e=ij$ we also write
$\mb w_e$ for $\mb w_{ij}$.  Reversing the edge changes only
the sign, which affects neither its length nor its outer product.

\medskip
\noindent\emph{Tree determinants.}
Identify the vertices $1,\ldots,n+1$ of the complete graph
$\K_{n+1}$ with the vertices $\mb n_1,\ldots,\mb n_{n+1}$ of the
reference simplex.  To each edge $ij$ attach the scaled vector
$\mb w_{ij}$ of \eqref{eq:zone-vector}.  We claim that $n$ of
these vectors have absolute determinant one if their edges form
a spanning tree, and zero otherwise.

If the chosen subgraph contains a cycle, orient the edges of
the cycle consistently around it.  The scaled differences of successive
vertices sum to zero, giving a linear dependence.
If there is no cycle, start with
$n+1$ isolated vertices and add the chosen edges one at a time.
Each joins two components, so after $n$ steps we have a spanning tree.

For a tree, multiply the matrix of its edge vectors on the left by
the matrix with rows $\mb n_1^T,\ldots,\mb n_n^T$.  The absolute
determinant is unchanged by our normalization.  By \eqref{eq:zone-vector}
the result is the reduced incidence matrix of the tree.  Each
column records $1$ and $-1$ at the endpoints of the edge and zeros
elsewhere, with the row for vertex $n+1$ omitted.
A longest path ends at two leaves, vertices incident to just one
edge.  Choose a leaf other than $n+1$.  Expanding along its row,
whose sole nonzero entry is $\pm1$, deletes the leaf and its edge.
Induction gives absolute determinant one for every tree.

With weights $\rho_e\ge0$, form the \emph{zone matrix} $B_\rho$
below.  Since only trees contribute in the Cauchy--Binet formula
\eqref{eqn:cauchy-binet}, its determinant is the total tree weight.
\begin{equation}\label{eq:zone-tree}
 B_\rho:=\sum_{e\in\E}\rho_e\mb w_e\mb w_e^T,
 \qquad \det B_\rho=\tau(\rho).
\end{equation}
The same pairings recover individual weights.  For $i\ne j$,
only $\mb w_{ij}$ has nonzero inner products with both $\mb n_i$
and $\mb n_j$, and their product is $-1$.  Thus
\begin{equation}\label{eq:beta-recovery}
 \mb n_i^TB_\rho\mb n_j=-\rho_{ij}\qquad(i\ne j).
\end{equation}
If $B_\rho$ is scalar, the weights agree by \eqref{eq:normal-gram}.
Conversely, equal weights make the pairings $\mb n_i^TB_\rho\mb n_j$
constant off the diagonal.  Their row sums vanish since
$\sum_j\mb n_j=0$, so the pairings are proportional to
\eqref{eq:normal-gram}.  Since the vertices $\mb n_i$ span $\R^n$, $B_\rho$ is scalar.

\subsection{A weighted simplex inequality}

\begin{theorem}[weighted simplex inequality]\label{thm:weighted-simplex}
Let $\mb v_1,\ldots,\mb v_{n+1}\in\R^n$ be affinely independent, and put
\[
 \ell_{ij}:=|\mb v_i-\mb v_j|,
 \qquad
 \delta:=|\det(\mb v_2-\mb v_1,\ldots,\mb v_{n+1}-\mb v_1)|.
\]
For nonnegative edge weights $\rho_e$ with $\tau(\rho)>0$,
\begin{equation}\label{eq:weighted-simplex}
 \sum_{e\in\E}\rho_e\ell_e
 \ge c_n\bigl(\delta\,\tau(\rho)\bigr)^{1/n}.
\end{equation}
Equality holds if and only if the simplex is regular and all the
edge weights are equal.
\end{theorem}

\begin{proof}
The $n$ edges of $\K_{n+1}$ incident to vertex $1$ form a
spanning tree called a \emph{star}.  Its vectors $\mb w_{i1}$
in the regular reference simplex form a basis by
Section~\ref{subsec:reference}.  On this basis define $M$ by
\[
 M\mb w_{i1}:=\mb v_i-\mb v_1\qquad(2\le i\le n+1).
\]
Subtraction gives $M\mb w_{ij}=\mb v_i-\mb v_j$.
The reference star has absolute determinant one.  Its image
has absolute determinant $\delta$, which is $n!$ times the volume
of the given simplex.  Hence $|\det M|=\delta$.

Since $\tau(\rho)>0$, the positive-weight edges contain a spanning
tree.  Apply Lemma~\ref{lem:length} to the scaled reference
edges with $\rho_e>0$, which therefore span $\R^n$.  Their
common length $n/c_n$ gives $H=(c_n/n)B_\rho$, so \eqref{eq:zone-tree} yields
\[
 \sum_{i<j}\rho_{ij}\ell_{ij}
 =\sum_{i<j}\rho_{ij}|M\mb w_{ij}|
 \ge n\bigl(\delta\det H\bigr)^{1/n}
 =c_n\bigl(\delta\tau(\rho)\bigr)^{1/n}.
\]

For equality, the reference edges of a positive-weight spanning tree
must be eigenvectors of $R:=(M^TM)^{1/2}$.  Edges sharing a vertex
are nonorthogonal, since they belong to an equilateral triangle.
Eigenvectors of a symmetric matrix for distinct eigenvalues are
orthogonal, so the two edges have the same eigenvalue.  Following
successive edges of the tree gives one eigenvalue on a basis.
Thus $R$ is scalar and $M$ is a similarity, so the simplex is regular.
The second equality condition in Lemma~\ref{lem:length} makes $RH$
scalar.  Hence $B_\rho$ is scalar and all weights agree by
\eqref{eq:beta-recovery} and \eqref{eq:normal-gram}.

Conversely, if the simplex is regular, the Gram matrices of the two
stars are proportional, since in each star the lengths agree and
the angles are $60^\circ$.  Thus $M$ is a similarity.  Equal weights
make $B_\rho$ scalar, giving both equality conditions.
\end{proof}

Consider the zonotope
$\Z_\rho:=\sum_{i<j}[0,\rho_{ij}(\mb v_i-\mb v_j)]$
obtained by scaling each edge of the simplex by its weight and
adding the resulting segments.  Its volume is $\delta\tau(\rho)$
by \eqref{eq:zonotope-volume} and the tree determinant calculation.
Its first intrinsic volume is the sum of the segment lengths
$\sum_e\rho_e\ell_e$, a fixed multiple of the mean width
\cite[Corollary~1 and Remark~1]{JoosLangi2023}.
Thus \eqref{eq:weighted-simplex} bounds mean width at fixed volume.
In dimension three this also follows from L\'angi's theorem
\cite{Langi2022}.

\subsection{Balanced frames and reciprocal edges}

The vertices of the regular reference simplex sum to zero, and
any $n$ are independent.  A family
$\mb u=(\mb u_1,\ldots,\mb u_{n+1})$ in $\R^n$ with these
properties is a \emph{balanced frame}.  Put
\[
 \absdetu:=|\det(\mb u_1,\ldots,\mb u_n)|.
\]
This is the absolute determinant of any $n$ frame vectors.
Indeed, replacing one of the first $n$ columns by
$\mb u_{n+1}=-\sum_{k=1}^n\mb u_k$ changes only the sign of
the determinant.
The frame is \emph{regular} if, for some $a>0$,
\begin{equation}\label{eq:regular-frame}
 \mb u_i\cdot\mb u_j=a\bigl((n+1)\delta_{ij}-1\bigr).
\end{equation}
For $i\ne j$, define the \emph{reciprocal edge} $\mb w_{ij}$ of
the frame $\mb u$ by
\begin{equation}\label{eq:reciprocal-pairing}
 \mb u_k\cdot\mb w_{ij}
 =\absdetu\,(\delta_{ki}-\delta_{kj})
 \qquad(k\in[n+1]).
\end{equation}
Any $n$ of these equations determine $\mb w_{ij}$ uniquely.
The remaining equation follows because both sides sum to zero
over $k$.  In particular, $\mb w_{ji}=-\mb w_{ij}$.
For the vertices
$\mb u_k=\mb n_k$ of the regular reference simplex we have
$\absdetu=1$, so \eqref{eq:reciprocal-pairing} gives exactly the
scaled edges $\mb w_{ij}$ of \eqref{eq:zone-vector}.

\begin{samepage}
To construct $\mb w_{ij}$, omit $\mb u_i$ and $\mb u_j$ from the
frame and form the cofactor $\mb c_I$ of the remaining $n-1$ frame
vectors, where $I:=[n+1]\setminus\{i,j\}$.  By
\eqref{eq:cofactor-definition}, $\mb c_I$ is perpendicular to
$\mb u_k$ for every $k\in I$.  Appending $\mb u_i$ gives
$\mb c_I\cdot\mb u_i=\pm\absdetu$.  Since the frame sums to
zero, $\mb c_I\cdot\mb u_j$ has the opposite sign and the same
magnitude.  Thus $\mb w_{ij}=\pm\mb c_I$, with the sign fixed by
\eqref{eq:reciprocal-pairing}.
\par\end{samepage}

\begin{samepage}
\begin{corollary}[balanced-frame inequality]\label{cor:balanced-frame}
Let $\mb u=(\mb u_1,\ldots,\mb u_{n+1})$ be a balanced frame
with reciprocal edges $\mb w_{ij}$.  Let $\rho_{ij}\ge0$ and suppose
$A:=\sum_{i<j}\rho_{ij}\mb w_{ij}\mb w_{ij}^T$ is positive definite.
Then
\begin{equation}\label{eq:balanced-frame}
 \sum_{i<j}\rho_{ij}|\mb w_{ij}|
 \ge c_n\left(\frac{\det A}{\absdetu^{\,n-1}}\right)^{1/n}.
\end{equation}
Equality holds if and only if the frame is regular and all
$\rho_{ij}$ are equal.
\end{corollary}
\end{samepage}

\begin{proof}
We obtain the reciprocal edges of $\mb u$ by applying one
linear map to the scaled edges of the regular reference simplex
with vertices $\mb n_1,\ldots,\mb n_{n+1}$.
Choose $M$ so that
\[
 M^T\mb u_i=\absdetu\,\mb n_i
       \qquad(1\le i\le n+1).
\]
The first $n$ equations determine an invertible $M$.  Their negative
sum gives the last equation because both frames sum to zero.
By \eqref{eq:zone-vector},
\[
 \mb u_k\cdot M\bigl((n+1)^{-1/n}(\mb n_i-\mb n_j)\bigr)
 =\absdetu\,(\delta_{ki}-\delta_{kj}).
\]
The defining equations \eqref{eq:reciprocal-pairing} identify
the image of this scaled edge as $\mb w_{ij}$.  Thus the
reciprocal edges are the edge vectors of a simplex with vertices
\[
 \mb v_i:=(n+1)^{-1/n}M\mb n_i,\qquad
 \mb w_{ij}=\mb v_i-\mb v_j.
\]

Taking determinants in the first $n$ equations for $M$ gives
$|\det M|=\absdetu^{\,n}/\absdetu=\absdetu^{\,n-1}$.
Each spanning tree of scaled reference edges has absolute
determinant one.  The corresponding tree of reciprocal edges
therefore has absolute determinant $|\det M|$.  For the star at
vertex $1$ this is $n!$ times the volume of the reciprocal
simplex, so $\delta=\absdetu^{\,n-1}$ in
Theorem~\ref{thm:weighted-simplex}.
By the Cauchy--Binet formula \eqref{eqn:cauchy-binet},
\[
 \det A=\delta^2\tau(\rho)>0,\qquad
 \delta\tau(\rho)=\frac{\det A}{\absdetu^{\,n-1}}.
\]
The weighted simplex inequality \eqref{eq:weighted-simplex} now
gives \eqref{eq:balanced-frame}.

The reciprocal simplex is regular exactly when $M$ is a similarity.
Equivalently, $M^T$ is a similarity.  Since $M^T$ takes the given
frame to a multiple of the reference frame, this is precisely the
regularity condition \eqref{eq:regular-frame}.  The equality assertion
follows from Theorem~\ref{thm:weighted-simplex}.
\end{proof}

\section{Rhombic and elongated zonotopes}
\label{sec:rhombic}

In this section $\mb w_{ij}$ denotes the reciprocal edge of the
given balanced frame $\mb u$.  In both families below every nonzero
determinant of $n$ unweighted generators has absolute value
$\absdetu$.  Its square is therefore $\absdetu$ times its absolute
value.  This relates the Cauchy--Binet formula \eqref{eqn:cauchy-binet}
to the volume formula \eqref{eq:zonotope-volume}.  We use the
cofactors twice.  Their lengths give the surface area, and their
outer products give the adjugate in \eqref{eq:adj}.

\subsection{The rhombic class}

Let $\Z_{\mathrm r,n}$ denote a zonotope generated by the vectors of a
regular balanced frame, with equal positive weights.  Its similarity
class does not depend on the frame or the common weight.  Up to
similarity this is the orthogonal projection of an $(n+1)$-cube
onto a hyperplane perpendicular to a main diagonal.
For $n=3$ it is Kepler's regular rhombic dodecahedron.

\begin{theorem}[rhombic zonotopes]\label{thm:rhombic}
For a balanced frame $\mb u=(\mb u_i)_{i=1}^{n+1}$ and $\beta_i>0$, the
zonotope $\Z:=\sum_{i=1}^{n+1}[-\beta_i\mb u_i/2,\beta_i\mb u_i/2]$
satisfies
\begin{equation}\label{eq:rhombic}
 \iota_n(\Z)\ge 2c_n
 =n\sqrt2\,(n+1)^{1/(2n)}.
\end{equation}
Equality holds if and only if the frame is regular and all $\beta_i$
are equal.  Equivalently, $\Z$ is similar to $\Z_{\mathrm r,n}$.
\end{theorem}

This is the surface-area case of the intrinsic-volume theorem of
Jo\'os and L\'angi \cite[Theorem~3]{JoosLangi2023}.  The proof below
will also serve for the elongated family.

\begin{proof}
Set $B_\beta:=\sum_i\beta_i\mb u_i\mb u_i^T$ and $d:=\det B_\beta$.
Each $n$-column determinant of the frame has absolute value $\absdetu$.
By \eqref{eqn:cauchy-binet} and \eqref{eq:zonotope-volume},
\begin{equation}\label{eq:rhombic-det-volume}
 d=\absdetu\,\vol_n(\Z).
\end{equation}
For the reciprocal edge $\mb w_{ij}$ put
$\gamma_{ij}:=\prod_{k\notin\{i,j\}}\beta_k$.
Each choice of $n-1$ frame vectors omits a pair $i,j$.
The product of their weights is $\gamma_{ij}$ and their cofactor
is $\pm\mb w_{ij}$ by the construction following
\eqref{eq:reciprocal-pairing}.  The sign disappears both in the
outer product and in the length.  Thus \eqref{eq:adj} and \eqref{eq:zonotope-area} give
\[
 \adj B_\beta=\sum_{i<j}\gamma_{ij}\mb w_{ij}\mb w_{ij}^T,
 \qquad
 \frac12\area(\partial\Z)=\sum_{i<j}\gamma_{ij}|\mb w_{ij}|.
\]
Since $B_\beta$ is positive definite, so is $\adj B_\beta=dB_\beta^{-1}$,
and $\det(\adj B_\beta)=d^{n-1}$.  Corollary~\ref{cor:balanced-frame}
with weights $\gamma_{ij}$ and \eqref{eq:rhombic-det-volume} now give
\begin{equation}\label{eq:rhombic-chain}
 \frac12\area(\partial\Z)
 \ge c_n\left(\frac{\det(\adj B_\beta)}{
                          \absdetu^{\,n-1}}\right)^{1/n}
 =c_n\vol_n(\Z)^{(n-1)/n}.
\end{equation}
Equality forces a regular frame and equal $\gamma_{ij}$.
For distinct $i,j,k$ we have
$\gamma_{ij}/\gamma_{ik}=\beta_k/\beta_j$, so all $\beta_i$
are equal.  The converse follows from the equality
case of Corollary~\ref{cor:balanced-frame}.
\end{proof}

\begin{samepage}
For any $n+1$ generators with every $n$ independent, the unique
dependence up to scale has no zero coefficient.  Multiply each
generator by its coefficient to obtain a balanced frame and divide
its weight by the absolute value of that coefficient.  Reversing a
centered segment leaves it unchanged.
\par\end{samepage}

\subsection{One additional subset-sum direction}

We now add a segment parallel to a sum of frame vectors.  It
changes some cofactor weights without introducing a new normal
direction.  To see which weights change, we use the two expressions
for the direction of the extra segment.

\begin{samepage}
\begin{theorem}[elongated zonotopes]\label{thm:elongated}
Let $n\ge3$, let $\mb u=(\mb u_i)_{i=1}^{n+1}$ be a balanced frame, and let
$S\subset[n+1]$ satisfy $|S|,|S^c|\ge2$.  Put
\[
 \mb u_S:=\sum_{i\in S}\mb u_i=-\sum_{j\in S^c}\mb u_j.
\]
For $\beta_i>0$ and $t\ge0$, the zonotope
\begin{equation}\label{eq:elongated-family}
 \Z_t:=\sum_{i=1}^{n+1}[-\beta_i\mb u_i/2,\beta_i\mb u_i/2]
                +[-t\mb u_S/2,t\mb u_S/2]
\end{equation}
satisfies $\iota_n(\Z_t)\ge2c_n$.  Equality holds if and only if
$t=0$, the frame is regular, and all $\beta_i$ are equal.
For $t>0$ the bound is strict and is sharp on the closure of this family.
\end{theorem}
\end{samepage}

\begin{proof}
Set $B_\beta:=\sum_i\beta_i\mb u_i\mb u_i^T+t\mb u_S\mb u_S^T$.
Here $B_\beta$ includes the extra segment.  First consider the
determinants of $n$ columns of
$(\mb u_1,\ldots,\mb u_{n+1},\mb u_S)$.  Without $\mb u_S$ their
absolute value is $\absdetu$.  With $\mb u_S$, exactly two
frame vectors, say $\mb u_i,\mb u_j$, are omitted.
We can write $\mb u_S$ as the sum over $S$ or as the negative sum
over $S^c$, since $\sum_k\mb u_k=0$.  If $i,j$ belong to the
same part of the partition $S,S^c$, use the other part.
Every summand then repeats a retained column, so the determinant vanishes.
If $i\in S$ and $j\in S^c$, subtracting the retained summands
leaves $\mb u_i$, giving absolute determinant $\absdetu$.
Interchanging $i,j$ covers the remaining case.
Thus each squared determinant in \eqref{eqn:cauchy-binet} is
$\absdetu$ times the corresponding absolute determinant in
\eqref{eq:zonotope-volume}, and
\begin{equation}\label{eq:elongated-det-volume}
 \det B_\beta=\absdetu\,\vol_n(\Z_t).
\end{equation}

To see the effect on cofactors, take $n=3$ and $S=\{1,2\}$.  Then
\[
 \mb u_1\times\mb u_S
 =\mb u_1\times(\mb u_1+\mb u_2)
 =\mb u_1\times\mb u_2=\pm\mb w_{34}.
\]
This adds $t\beta_1$ to the weight of $\mb w_{34}$.  The cofactor
with $\mb u_2$ adds $t\beta_2$, giving $\beta_1\beta_2+t(\beta_1+\beta_2)$
in all.

In general, a cofactor involving $\mb u_S$ contains exactly $n-2$ vectors
of the original frame.  Let $K$ be their index set and write
$\{i,j,\ell\}=[n+1]\setminus K$.

Expand $\mb u_S$ using the part of the partition $S,S^c$ that
contains fewer of the three omitted indices.  Each summand
$\pm\mb u_k$ with $k\in K$ repeats a column and contributes zero.
If $i,j,\ell$ all lie in one part, the expansion over the other
part therefore gives zero.  Otherwise call the two indices in
the same part $i,j$.  The lone index $\ell$ supplies the only
surviving summand, $\mb u_\ell$ if $\ell\in S$ and $-\mb u_\ell$
if $\ell\in S^c$.  The resulting $n-1$ frame vectors omit precisely
$\mb u_i,\mb u_j$, so their cofactor is
$\pm\mb w_{ij}$.  Grouping terms in \eqref{eq:adj} and
\eqref{eq:zonotope-area} gives
\begin{equation}\label{eq:elongated-adj-area}
 \adj B_\beta=\sum_{i<j}\gamma_{ij}\mb w_{ij}\mb w_{ij}^T,
 \qquad
 \frac12\area(\partial\Z_t)=\sum_{i<j}\gamma_{ij}|\mb w_{ij}|,
\end{equation}
where $\gamma_{ij}$ is the sum of the weights of all cofactors
in direction $\mb w_{ij}$.  Each pair retains its original weight
$\prod_{k\notin\{i,j\}}\beta_k$.  A pair in different parts receives
no further contribution.  For $i,j\in S$, each $\ell\in S^c$ gives
one additional term
\[
 t\prod_{k\notin\{i,j,\ell\}}\beta_k.
\]
The same holds with the parts interchanged.  Thus for $t>0$ precisely the pairs
in the same part gain weight.
Applying Corollary~\ref{cor:balanced-frame} to
\eqref{eq:elongated-adj-area} and using \eqref{eq:elongated-det-volume}
gives \eqref{eq:rhombic-chain} with $\Z_t$ in place of $\Z$.

Equality requires all $\gamma_{ij}$ to be equal.  Choose distinct
$i,j\in S$ and distinct $k,\ell\in S^c$.  At $t=0$ the products
$\gamma_{ij}\gamma_{k\ell}$ and $\gamma_{ik}\gamma_{j\ell}$ contain
the same factors $\beta_m$ with the same multiplicities.  For $t>0$
both factors of the first product increase and both factors of the
second stay fixed.
Hence
\[
 \gamma_{ij}\gamma_{k\ell}>\gamma_{ik}\gamma_{j\ell}
 \qquad(t>0),
\]
which rules out equality.  At $t=0$ the equality statement follows
from Theorem~\ref{thm:rhombic}.  For a regular frame with equal weights,
\eqref{eq:zonotope-volume} and \eqref{eq:zonotope-area} give continuity
of volume and area as $t\downarrow0$, proving sharpness.
\end{proof}

For $n=3$ both parts have two elements, giving the usual elongated
dodecahedral direction.  The restriction to the subset-sum family
\eqref{eq:elongated-family} is essential to the cofactor argument.

\section{Graphical zonotopes and canonical position}
\label{sec:graphical}

\subsection{Trees, cuts, and facets}

We return to the vertices $\mb n_1,\ldots,\mb n_{n+1}$ of the
regular reference simplex of Section~\ref{subsec:reference}.
From now on $\mb w_{ij}$ denotes the reciprocal edge of this
particular frame, namely $(n+1)^{-1/n}(\mb n_i-\mb n_j)$.
Attach the weights $\beta_{ij}$ to the edges of the
complete graph $\K_{n+1}$.  Write $\beta>0$ if every edge
weight is positive.

For $\beta>0$ and a real matrix $M\in\SL(n,\R)$ of determinant
one, consider
\begin{equation}\label{eq:param}
 \Z(\beta,M):=
 \sum_{ij\in\E}
 [-\beta_{ij}M\mb w_{ij}/2,\beta_{ij}M\mb w_{ij}/2].
\end{equation}
The zonotope is \emph{graphical} because each edge $ij$ of
$\K_{n+1}$ supplies a segment parallel to $M(\mb n_i-\mb n_j)$.
Write
$\Z_{\mathrm p,n}:=\Z(\mb1,I_n)$ for the symmetric permutohedron.
For $n=3$ this is the Archimedean truncated octahedron.

Here $B_\beta$ denotes the zone matrix of \eqref{eq:zone-tree},
formed from the scaled edges before $M$ is applied.  Thus
\begin{equation}\label{eq:Bbeta}
 B_\beta=\sum_{e\in\E}\beta_e\mb w_e\mb w_e^T,
 \qquad d:=\det B_\beta=\tau(\beta).
\end{equation}
The $n$ edges incident to vertex $n+1$ form a spanning tree,
so their vectors $\mb w_{i,n+1}$ span $\R^n$.  The zone matrix $B_\beta$ is
positive definite, since
$\mb x^TB_\beta\mb x=\sum_e\beta_e(\mb x\cdot\mb w_e)^2>0$
for $\mb x\ne0$.

Deleting an edge from a spanning tree of $\K_{n+1}$ leaves two
connected components.  Their vertex sets give an unordered
partition $b=\br{S\mid S^c}$ of $[n+1]$ into two nonempty parts.
The edges of $\K_{n+1}$ joining the two parts form the \emph{cut}
associated with $b$.  We also refer to $b$ itself as a cut.
We shall see that the cuts index the opposite facet pairs
of $\Z(\beta,M)$.

Let $\F$ be the family of these partitions.  Choose either
part as $S$ and put
\begin{equation}\label{eq:bond-normal}
 \mb n_b:=\sum_{i\in S}\mb n_i,
 \qquad
 \gamma_b:=\tau_S(\beta)\tau_{S^c}(\beta).
\end{equation}
Here $\tau_S$ is the spanning-tree polynomial of the complete graph
on $S$, with $\tau_{\{i\}}=1$.  Thus $\gamma_b$ is the total weight
of the forests consisting of a spanning tree on each side of the cut.

We call $\mb n_b$ a \emph{cut normal}.  Interchanging $S$ and $S^c$
reverses its sign because the vertices $\mb n_i$ sum to zero.
For the \emph{singleton cut} isolating vertex $i$ we write
$\br i$ and take $\mb n_i$ as its normal.  Complementary subsets
give the same cut, so there are $(2^{n+1}-2)/2=2^n-1$ cuts.  Summing \eqref{eq:normal-gram}
over $i,j\in S$ gives
\begin{equation}\label{eq:normal-length}
 |\mb n_b|^2=(n+1)^{-(n-1)/n}|S|\,|S^c|.
\end{equation}

\begin{proposition}[tree and cut formulas]\label{prop:tree-cut}
For the graphical zonotope $\Z(\beta,M)$ of \eqref{eq:param}
with $\beta>0$, the opposite facet pairs are indexed by the
cuts $b\in\F$, and
\begin{align}
 \vol_n(\Z(\beta,M))&=d=\tau(\beta),\label{eq:volume}\\
 \adj B_\beta&=\sum_{b\in\F}\gamma_b\mb n_b\mb n_b^T,
                                      \label{eq:adjB}\\
 \frac12\area(\partial\Z(\beta,M))
 &=\sum_{b\in\F}\gamma_b|M^{-T}\mb n_b|.
                                      \label{eq:surface-area}
\end{align}
The area of one facet in pair $b$ is $\gamma_b|M^{-T}\mb n_b|$.
Finally, the quadratic value of $B_\beta$ on a cut normal is the total weight of the edges crossing the cut.  Thus
\begin{equation}\label{eq:rb}
 r_b:=\mb n_b^TB_\beta\mb n_b
 =\sum_{\substack{i\in S\,,\ j\in S^c}}\beta_{ij}.
\end{equation}
\end{proposition}

\begin{proof}
By Section~\ref{subsec:reference} the nonzero $n$-column determinants
of the reference edges correspond to spanning trees and have absolute
value one.  Applying $M$ preserves them, since $\det M=1$.  The
volume formula \eqref{eq:zonotope-volume} and \eqref{eq:Bbeta}
therefore give \eqref{eq:volume}.

First take $M=I_n$.  By \eqref{eq:zone-vector},
$\mb n_b\cdot\mb w_{ij}$ is zero for edges within a part and
$\pm1$ for edges joining the parts.  This proves \eqref{eq:rb}.
To find the supporting face with normal $\mb n_b$, maximize
$\mb n_b\cdot\mb x$ on each generating segment separately.
A crossing edge contributes just one endpoint.  For an edge
within either part, the whole segment is free to vary in the face.
A tree in each part supplies
$(|S|-1)+(|S^c|-1)=n-1$ independent directions, since adding
a crossing edge gives a spanning tree.  Thus the face is a facet.

Conversely, a facet is a translate of the sum of its free segments.
Choose $n-1$ independent directions among them.  Their edges in
$\K_{n+1}$ contain no cycle and hence form a forest.  It has
$(n+1)-(n-1)=2$ components, counting isolated vertices.  The two components
determine the cut, and $\mb n_b$ is perpendicular to all the chosen
directions.  Different cuts give different normal lines, since
\eqref{eq:zone-vector} recovers the crossing edges from the line.

Let $I$ be the edge set of such a forest.  Its cofactor $\mb c_I$
is formed from the $n-1$ scaled edge vectors $\mb w_j$ with $j\in I$.
It is parallel to the cut normal $\mb n_b$.  To fix its length,
adjoin any crossing edge $e$.  The result is a spanning tree, so
\[
 |\mb c_I\cdot\mb w_e|
  =|\det\bigl((\mb w_j)_{j\in I},\mb w_e\bigr)|=1
  =|\mb n_b\cdot\mb w_e|.
\]
The two parallel vectors therefore satisfy $\mb c_I=\pm\mb n_b$.
Choosing one tree on each part gives each such forest once, with
total weight $\tau_S(\beta)\tau_{S^c}(\beta)=\gamma_b$.
Thus \eqref{eq:adj} gives \eqref{eq:adjB}, and the volume formula
\eqref{eq:zonotope-volume} in the supporting hyperplane gives
facet area $\gamma_b|\mb n_b|$.

For general $M$, the cofactor rule \eqref{eq:cofactor-map} replaces
$\mb n_b$ by $M^{-T}\mb n_b$.  Each cut accounts for two opposite
facets of equal area, giving the factor $1/2$ in \eqref{eq:surface-area}.
\end{proof}

By continuity the volume, adjugate and total surface-area formulas
remain valid for nonnegative weights whenever the zonotope is full
dimensional.  A cut with zero coefficient then gives no facet.
The entries of $B_\beta$ and the polynomials $d,\gamma_b,r_b$ are
homogeneous in $\beta$ of degrees $1,n,n-1,1$, respectively.

\subsection{Canonical affine position}

Fix the edge weights $\beta>0$ and vary the determinant-one map
$M$ in \eqref{eq:param}.  The generators transform by $M$ and the
cut normals by $M^{-T}$.  We first choose $M$ to make the
transformed zone matrix $MB_\beta M^T$ scalar.  Since $B_\beta$
is positive definite, its positive square root is invertible.
Put
\begin{equation}\label{eq:canonical}
 \M_\beta:=d^{1/(2n)}B_\beta^{-1/2},
 \qquad \mathring{\Z}_\beta:=\Z(\beta,\M_\beta).
\end{equation}
Indeed, $\det\M_\beta=d^{1/2}(\det B_\beta)^{-1/2}=1$ and
$\M_\beta B_\beta\M_\beta^T=d^{1/n}I_n$.
For the canonical representative $\mathring{\Z}_\beta$, let
$\widehat{\mb n}_b$ and $\widehat\gamma_b$ be the unit normal and
area of one facet in the pair indexed by $b$.  The squared length
of the transformed cut normal is now a common multiple of the cut
weight $r_b$ in \eqref{eq:rb}.
Since $\M_\beta^{-T}\mb n_b=d^{-1/(2n)}B_\beta^{1/2}\mb n_b$
and $|B_\beta^{1/2}\mb n_b|^2=r_b$,
Proposition~\ref{prop:tree-cut} gives
\begin{equation}\label{eq:canonical-data}
 \widehat{\mb n}_b=\frac{B_\beta^{1/2}\mb n_b}{\sqrt{r_b}},
 \qquad \widehat\gamma_b=d^{-1/(2n)}\gamma_b\sqrt{r_b}.
\end{equation}
Weighting the projections onto the normal lines by the area of
one facet in each pair gives the surface-area tensor
\begin{equation}\label{eq:Hbeta}
 H_\beta:=\sum_{b\in\F}\widehat\gamma_b
                    \widehat{\mb n}_b\widehat{\mb n}_b^T.
\end{equation}
Each projection has trace one.  As we count one facet in each
pair, $\tr H_\beta=\sum_b\widehat\gamma_b
=\tfrac12\area(\partial\mathring{\Z}_\beta)$.
\begin{proposition}[affine reduction]\label{prop:affine}
For every $\beta>0$ and $M\in\SL(n,\R)$,
\begin{equation}\label{eq:surface-detH}
 \area(\partial\Z(\beta,M))\ge2n(\det H_\beta)^{1/n}.
\end{equation}
\end{proposition}

\begin{proof}
The map $A:=M\M_\beta^{-1}$ carries $\mathring{\Z}_\beta$ to
$\Z(\beta,M)$ and has determinant one.  By the cofactor rule
\eqref{eq:cofactor-map}, the area of each facet is multiplied by the
length of the image of its unit normal under $A^{-T}$.  Thus
\begin{equation}\label{eq:normal-length-sum}
 \frac12\area(\partial\Z(\beta,M))
 =\sum_{b\in\F}\widehat\gamma_b|A^{-T}\widehat{\mb n}_b|.
\end{equation}
The unit normals for the singleton cuts span $\R^n$ by
\eqref{eq:canonical-data}, since $B_\beta^{1/2}$ is invertible
and the reference vertices $\mb n_i$ span $\R^n$.
Apply Lemma~\ref{lem:length}
to the unit normals with weights $\widehat\gamma_b$ and map $A^{-T}$.
The matrix $H$ of the lemma is exactly $H_\beta$ in
\eqref{eq:Hbeta}, and $\det(A^{-T})=1$.
\end{proof}

\section{Weighted averaging and equality}
\label{sec:averaging}

The square roots of the cut weights enter $H_\beta$ through
\eqref{eq:canonical-data}.  In the determinant expansion each
basis of normals contributes a term involving an inverse square
root.  Jensen's inequality allows us to take a single inverse
square root after averaging.  The two polynomials needed for this
average are
\begin{equation}\label{eq:phi-psi}
 \varphi:=\det\left(\sum_{b\in\F}
              \frac{\gamma_b}{|\mb n_b|}\mb n_b\mb n_b^T\right),
 \qquad
 \psi:=d^{2n-3}\det\left(\sum_{b\in\F}
              \frac{\gamma_b r_b}{|\mb n_b|^3}\mb n_b\mb n_b^T\right).
\end{equation}
Here the lengths $|\mb n_b|$ refer to the regular reference
simplex and are independent of the weights.  Recall that $\gamma_b$
sums the weights of forests with a tree on each side of the cut,
whereas $r_b$ sums the weights of the edges crossing it.
Thus $\gamma_b,r_b,d$ have degrees $n-1,1,n$, respectively,
and the two determinants have degrees
$n(n-1)$ and $n^2$.  With the factor $d^{2n-3}$ included,
$\psi$ has the same degree as $\varphi^3$.  Both are positive for
$\beta>0$ because the singleton normals span $\R^n$.

\begin{theorem}[graphical zonotope inequality]\label{thm:graphical}
For every positive zone vector $\beta$ and every $M\in\SL(n,\R)$,
\begin{equation}\label{eq:graphical-bound}
 \iota_n(\Z(\beta,M))
 \ge 2n\left(\frac{\varphi(\beta)^3}{\psi(\beta)}\right)^{1/(2n)}.
\end{equation}
Equality holds if and only if all zone weights are equal and
$M\in\SO(n)$, where $\SO(n)$ is the group of orthogonal matrices
of determinant one.
\end{theorem}

\begin{proof}
\emph{Averaging over bases.}
We shall obtain all three determinants from a single formula by
varying the weights of the cut normals.  For a family
$f=(f_b)_{b\in\F}$ of positive numbers, put
\begin{equation}\label{eq:calibrated-basis-data}
 D(f):=\det\left(\sum_{b\in\F}
         \frac{\gamma_b f_b}{|\mb n_b|}\mb n_b\mb n_b^T\right),
 \qquad \hat r_b:=\frac{r_b}{|\mb n_b|^2}.
\end{equation}
Thus $\hat r_b$ is the value of the quadratic form $B_\beta$ on
the unit vector in the direction of $\mb n_b$.  For the constant
family $f_b=1$ and the family $\hat r:=(\hat r_b)_{b\in\F}$,
\eqref{eq:phi-psi} gives
\[
 D(1)=\varphi,\qquad D(\hat r)=\frac{\psi}{d^{2n-3}}.
\]

Let $\B$ consist of the $n$-element sets $I$ of cuts whose normals
form a basis.  By the Cauchy--Binet formula \eqref{eqn:cauchy-binet},
\[
 D(f)=\sum_{I\in\B}\det(\mb n_b:b\in I)^2
                \prod_{b\in I}\frac{\gamma_b f_b}{|\mb n_b|}.
\]
For $f_b=1$ the summands are positive.  Dividing each by $D(1)$
gives a probability $\hat p_I$ for each basis $I$.  Thus $D(f)/D(1)$
is the average of the product of the $f_b$ over a randomly chosen
basis.  With $\hat r_I$ denoting the corresponding product for
$f=\hat r$, we have
\begin{equation}\label{eq:scalar-basis-sums}
 \frac{D(f)}{D(1)}
 =\sum_{I\in\B}\hat p_I\prod_{b\in I}f_b,
 \qquad
 \hat r_I:=\prod_{b\in I}\hat r_b.
\end{equation}

For the third determinant take $f=\hat r^{-1/2}$, that is,
$f_b=\hat r_b^{-1/2}$.  Then
$f_b/|\mb n_b|=1/\sqrt{r_b}$.  By \eqref{eq:canonical-data}
and \eqref{eq:Hbeta},
\[
 H_\beta=d^{-1/(2n)}B_\beta^{1/2}
 \left(\sum_{b\in\F}\frac{\gamma_b}{\sqrt{r_b}}\mb n_b\mb n_b^T\right)
 B_\beta^{1/2}.
\]
The scalar factor contributes $d^{-1/2}$ to the determinant
and the two square roots of $B_\beta$ together contribute $d$.
Thus
\begin{equation}\label{eq:detH-D}
 \det H_\beta=d^{1/2}D(\hat r^{-1/2}).
\end{equation}
Apply \eqref{eq:scalar-basis-sums} with $f=\hat r^{-1/2}$ and
$f=\hat r$.  Jensen's inequality for the strictly convex function
$x\mapsto x^{-1/2}$ on $x>0$ gives
\[
 \frac{D(\hat r^{-1/2})}{D(1)}
 =\sum_{I\in\B}\hat p_I\hat r_I^{-1/2}
 \ge\left(\sum_{I\in\B}\hat p_I\hat r_I\right)^{-1/2}
 =\left(\frac{D(\hat r)}{D(1)}\right)^{-1/2}.
\]
Substitution in \eqref{eq:detH-D} gives
\begin{equation}\label{eq:detH-ac}
 \det H_\beta
 \ge d^{1/2}\frac{D(1)^{3/2}}{D(\hat r)^{1/2}}
 =d^{n-1}\frac{\varphi^{3/2}}{\psi^{1/2}}.
\end{equation}
Taking the $n$th root in \eqref{eq:detH-ac} and using the
surface area bound \eqref{eq:surface-detH} gives a factor
$d^{(n-1)/n}$.  By \eqref{eq:volume} this is exactly the volume
factor in the denominator of $\iota_n$, proving
\eqref{eq:graphical-bound}.

\medskip
\noindent\emph{Equality determines the weights.}
Suppose equality holds in \eqref{eq:graphical-bound}.  Both Jensen's
inequality and the affine reduction must then be sharp.
Strict convexity and the positivity of all $\hat p_I$ force the
products $\hat r_I$ to agree for every basis.

The singleton cut normals are the vertices $\mb n_i$ of the
regular reference simplex.  Any $n$ of them form a basis.
Compare the basis omitting $\mb n_i$ with the one omitting
$\mb n_j$.  Cancelling the $n-1$ common factors in their products
gives $\hat r_{\br i}=\hat r_{\br j}$.

Let $a$ be this common value.  For any remaining cut
$b=\br{S\mid S^c}$, choose $i\in S$ and
$j\in S^c$.  In the singleton basis omitting $\mb n_j$, replace
$\mb n_i$ by
\[
 \mb n_b=\mb n_i+\sum_{k\in S\setminus\{i\}}\mb n_k.
\]
This adds a sum of other basis vectors to one column, preserving
the determinant.  Only one factor changes in the product, so
$\hat r_b=a$ for every cut.

Thus $\mb n_b^TB_\beta\mb n_b=a|\mb n_b|^2$ for every cut normal.
Apply this identity to $\mb n_i+\mb n_j$, a cut normal up to sign,
and subtract the identities for $\mb n_i$ and $\mb n_j$.  We get
\[
 2\mb n_i^TB_\beta\mb n_j=2a\,\mb n_i\cdot\mb n_j\qquad(i\ne j).
\]
Together with the diagonal identities this gives $B_\beta=aI_n$,
since the $\mb n_i$ span $\R^n$.  Now
$\beta_{ij}=-a\,\mb n_i\cdot\mb n_j$ by \eqref{eq:beta-recovery},
so all weights are equal by \eqref{eq:normal-gram}.
Also $d=\det B_\beta=a^n$, so the canonical map
$\M_\beta=d^{1/(2n)}B_\beta^{-1/2}$ is the identity.

\medskip
\noindent\emph{Equality determines the map.}
The map $A=M\M_\beta^{-1}$ in \eqref{eq:normal-length-sum}
is now $M$, and the canonical singleton normals point along
the reference vertices $\mb n_i$.  Equality in Lemma~\ref{lem:length}
therefore makes each $\mb n_i$ an eigenvector of
$R:=(M^{-1}M^{-T})^{1/2}$.
By \eqref{eq:normal-gram} no two of these eigenvectors are
orthogonal.  Since $R$ is symmetric, they all have the same
eigenvalue.  They span $\R^n$, so $R$ is scalar.  Since $\det R=1$, we have $R=I_n$.
Thus $M$ is orthogonal and $\det M=1$ gives $M\in\SO(n)$.

\medskip
\noindent\emph{The converse.}
Suppose the weights agree and $M\in\SO(n)$.  By
Section~\ref{subsec:reference}, $B_\beta$ is scalar.  Thus
$\M_\beta=I_n$ and all the $\hat r_b$ are equal, giving equality
in Jensen's inequality.

Every permutation of the regular frame preserves its Gram matrix
and hence is realized by an orthogonal map.  The map permutes the
cut-normal lines and preserves the corresponding facet areas, since
for equal weights $\gamma_b$ and $|\mb n_b|$ depend only on the sizes
of the parts.  It therefore leaves $H_\beta$ invariant.  The pairings
$\mb n_i^TH_\beta\mb n_j$ are constant off the diagonal and their
row sums vanish.  As in the argument following \eqref{eq:beta-recovery},
this makes $H_\beta$ scalar.  Since $R=I_n$, both equality conditions
of Lemma~\ref{lem:length} hold in the affine reduction.
\end{proof}

\section{Three-dimensional parallelohedra}
\label{sec:three-dimensional}

We now set $n=3$.  The six edges of a tetrahedron give a common
description of the five Fedorov types.  We first treat the case in which
all six directions occur.  The other types arise by deleting
directions.

\subsection{The six-zone model}\label{subsec:six-zone}

For the vertices of the regular reference tetrahedron we take
\[
 \begin{aligned}
 \mb n_1&=2^{-2/3}(1,1,1),&
 \mb n_2&=2^{-2/3}(1,-1,-1),\\
 \mb n_3&=2^{-2/3}(-1,1,-1),&
 \mb n_4&=2^{-2/3}(-1,-1,1).
 \end{aligned}
\]
These vectors sum to zero and $\det(\mb n_1,\mb n_2,\mb n_3)=1$.
In three dimensions the cofactor of two vectors is their cross
product.  Thus the construction of the reciprocal edges following
\eqref{eq:reciprocal-pairing} gives
\[
 \mb w_{ij}=\pm(\mb n_k\times\mb n_\ell),
 \qquad \{i,j,k,\ell\}=[4].
\]
For example, $\mb n_1\times\mb n_2=\pm\mb w_{34}$.
Changing the sign leaves the centered segment unchanged.
This complementary indexing converts the six directions of
L\'angi \cite[\S2.1]{Langi2022} to those of \eqref{eq:param}.
In that description every parallelohedron of truncated-octahedral
type is generated, up to translation, by positive multiples of the
six cross products of four spanning vectors $\mb v_i$ with
$\sum_i\mb v_i=0$ (see also \cite[Lemma~1]{McMullen1975}).
The unique linear map $A$ taking the first three $\mb n_i$ to
the first three $\mb v_i$ is invertible.  It takes the fourth to
the fourth since both frames sum to zero.  The cofactor rule
\eqref{eq:cofactor-map} gives
\[
 \mb v_i\times\mb v_j=(\adj A)^T(\mb n_i\times\mb n_j).
\]
Since $\det((\adj A)^T)=(\det A)^2$, divide $(\adj A)^T$
by $|\det A|^{2/3}$ and multiply each weight by the same factor.
The resulting matrix has determinant one, as in \eqref{eq:param}.
For the other types some weights vanish.  We specify the surviving
edges in each case below.
Figure~\ref{fig:1} illustrates the six parallel classes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2]
  \def\off{0.5}                 
  \pgfmathsetmacro{\rt}{sqrt(3)/2}

  \coordinate (A) at (1,0);
  \coordinate (B) at (0.5,\rt);
  \coordinate (C) at (-0.5,\rt);
  \coordinate (D) at (-1,0);
  \coordinate (E) at (-0.5,-\rt);
  \coordinate (F) at (0.5,-\rt);
  \coordinate (A1) at ($(A)+(\off*\rt,\off*0.5)$);
  \coordinate (B1) at ($(B)+(\off*\rt,\off*0.5)$);
  \coordinate (B2) at ($(B)+(0,\off)$);
  \coordinate (C2) at ($(C)+(0,\off)$);
  \coordinate (C1) at ($(C)+(-\off*\rt,\off*0.5)$);
  \coordinate (D1) at ($(D)+(-\off*\rt,\off*0.5)$);
  \coordinate (D2) at ($(D1)+(0,-\off)$);
  \coordinate (E2) at ($(D2)+(0.5,-\rt)$);
  \coordinate (E1) at ($(E)+(0,-\off)$);
  \coordinate (F1) at ($(F)+(0,-\off)$);
  \coordinate (F2) at ($(F1)+(\off*\rt,\off*0.5)$);
  \coordinate (A2) at ($(F2)+(0.5,\rt)$);


  \draw[thick,black] (A1) --  node[midway,anchor=south west,black]{12} (B1);
  \draw[thick,black] (A) -- (B);
  \draw[thick,black] (E) -- (D);
   \draw[thick,black] (E2) -- node[midway,anchor=north east,black]{12} (D2);

    \draw[thick,cyan] (A2) -- node[midway,anchor=north west,black]{13} (F2);
  \draw[thick,cyan] (A) -- (F);
  \draw[thick,cyan] (C) -- (D);
   \draw[thick,cyan] (C1) -- node[midway,anchor=south east,black]{13} (D1);

      \draw[thick,red] (C2) -- node[midway,anchor=south,black]{23} (B2);
  \draw[thick,red] (C) -- (B);
  \draw[thick,red] (E) -- (F);
   \draw[thick,red] (E1) -- node[midway,anchor=north,black]{23} (F1);

  \draw[thick,green] (C1) -- node[midway,anchor=south east,black]{34} (C2);
  \draw[thick,green] (B) -- (B1);
  \draw[thick,green] (A) -- (A1);
   \draw[thick,green] (F1) -- node[midway,anchor=north west,black]{34} (F2);

  \draw[thick,orange,dashed] (A1) -- node[midway,anchor=west,black]{14} (A2);
  \draw[thick,orange,dashed] (F) -- (F1);
  \draw[thick,orange,dashed] (E) -- (E1);
   \draw[thick,orange,dashed] (D1) -- node[midway,anchor=east,black]{14} (D2);

  \draw[thick,yellow] (B1) -- node[midway,anchor=south west,black] {24} (B2);
  \draw[thick,yellow] (C) -- (C1);
  \draw[thick,yellow] (D) -- (D1);
   \draw[thick,yellow] (E1) -- node[midway,anchor=north east,black] {24} (E2);
   \node at ($(B)!0.5!(C2)$) {$1$};
   \node at ($(A)!0.5!(F2)$) {$2$};
   \node at ($(D)!0.5!(E2)$){$3$};
   \node at (0,0) {$\bar4$};
\end{tikzpicture}
\caption{The six zones of a truncated octahedron, labelled by their
 directions $\R M\mb w_{ij}$.  Each zone contains six edges.
 Hidden edges are omitted.  In the symmetric model, the outward normals to
 facets $1,2,3,4$ form a regular tetrahedral frame.  Facet $4$ is
 opposite~$\bar4$.}
\label{fig:1}
\end{figure}

The seven facet pairs correspond to the four singleton cuts
$\F_{\rmh}=\{\br1,\br2,\br3,\br4\}$ and the three cuts into pairs
$\F_{\rms}=\{\br{12\mid34},\br{13\mid24},\br{14\mid23}\}$.

In the symmetric model a singleton cut leaves three free segments parallel
to the sides of an equilateral triangle.  Their equal lengths and
directions $60^\circ$ apart give a regular hexagon.  A cut into
pairs leaves the directions of two opposite edges of the regular
tetrahedron.  These are perpendicular by \eqref{eq:normal-gram}
and \eqref{eq:zone-vector}, so the two segments sum to a square.
Thus the eight regular hexagons and six squares have a common side
length.
The square-type facets of a general member are parallelograms.

For a singleton cut the opposite part is a triangle.  Its
three spanning trees are obtained by deleting one edge at a time.
For a cut into pairs each part has just one spanning tree.
Thus for $\{i,j,k,\ell\}=[4]$, \eqref{eq:bond-normal} gives
\begin{equation}\label{eq:three-gamma}
 \gamma_{\br i}
 =\beta_{jk}\beta_{j\ell}+\beta_{jk}\beta_{k\ell}
                         +\beta_{j\ell}\beta_{k\ell},
 \qquad
 \gamma_{\br{ij\mid k\ell}}=\beta_{ij}\beta_{k\ell}.
\end{equation}
A spanning tree of $\K_4$ is either a star or a path.  A star is
specified by its center, and a path by an ordering of the vertices
up to reversal.  Thus there are $4$ stars and $4!/2=12$ paths.
For $\beta=\mb1$ each tree has weight one, so $d=16$ by
\eqref{eq:volume}.  The forest weights and the lengths of the cut normals are
\begin{equation}\label{eq:Arch}
 \gamma_b=\begin{cases}3,&b\in\F_{\rmh},\\1,&b\in\F_{\rms},\end{cases}
 \qquad
 |\mb n_b|=\begin{cases}2^{-2/3}\sqrt3,&b\in\F_{\rmh},\\
                         2^{-2/3}2,&b\in\F_{\rms}.
             \end{cases}
\end{equation}
In \eqref{eq:surface-area} the four singleton cuts now contribute
$4\cdot3\sqrt3$ and the other three contribute $3\cdot2$, both
in units of $2^{-2/3}$.  Doubling and using $d=16$ gives
\[
 \area(\partial\Z_{\mathrm p,3})
 =12\,(1+2\sqrt3)2^{-2/3},
 \qquad
 \iota_3(\Z_{\mathrm p,3})=\frac{3(1+2\sqrt3)}{4^{2/3}}.
\]
To compare this value with the factor $2n$ in
\eqref{eq:graphical-bound}, write
\begin{equation}\label{eq:kappa}
 \iota_3(\Z_{\mathrm p,3})=6\kappa^{1/3},\qquad
 \kappa:=\frac{(1+2\sqrt3)^3}{128}.
\end{equation}

\subsection{Stars and paths}
\label{sec:tree-comparison}

The same seven cuts of $\K_4$ occur in both determinants in
\eqref{eq:phi-psi}.  To compare the determinants, we ask for the
probability that a given cut can be obtained by deleting an edge
of a random spanning tree.

\begin{proposition}[weighted trees on four vertices]\label{prop:tree-comparison}
For $n=3$ and all nonnegative edge weights,
\begin{equation}\label{eq:direct-zone-weight}
 \varphi(\beta)^3\ge\kappa^2\psi(\beta).
\end{equation}
\end{proposition}

Assume first that $\beta>0$.  Give each spanning tree $J$ of
$\K_4$ probability $d^{-1}\prod_{e\in J}\beta_e$, where $d=\tau(\beta)$
by \eqref{eq:volume}.  Fix a cut $b=\br{S\mid S^c}$ of $\K_4$.
An edge crosses $b$ if it has one endpoint in each part.
Deleting an edge of $J$
gives $b$ precisely when it is the only edge of $J$ crossing $b$.
Such a tree consists of a tree on each part and one edge joining
them.  By \eqref{eq:bond-normal} and \eqref{eq:rb},
\[
 \Pr(\text{exactly one edge of }J\text{ crosses }b)
 =\frac{\tau_S(\beta)\tau_{S^c}(\beta)}{d}
   \sum_{i\in S,\,j\in S^c}\beta_{ij}
 =\frac{\gamma_b r_b}{d}.
\]
A singleton cut arises precisely when its vertex is a leaf.
The three cuts into pairs are $b_1:=\br{12\mid34}$,
$b_2:=\br{13\mid24}$ and $b_3:=\br{14\mid23}$.  Put
\[
 p_i:=\frac{\gamma_{b_i}r_{b_i}}d,\qquad
 p:=p_1+p_2+p_3,\qquad q:=1-p.
\]
Thus $p_i$ is the probability that deleting some edge of $J$
gives the cut $b_i$.  For example, to obtain $b_1$, the tree must
contain $12$, $34$ and one edge joining them.  Choosing $13$ gives the path $2,1,3,4$.
Thus
\[
 p_1=\frac{\beta_{12}\beta_{34}}{d}
       (\beta_{13}+\beta_{14}+\beta_{23}+\beta_{24}).
\]
Only the middle edge of a path gives a cut into pairs on deletion.
Thus $p$ is the probability of a path and $q$ that of a star.

\medskip
\noindent\emph{The two determinants.}
In \eqref{eq:bond-normal} choose the part of each $b_i$ containing vertex $1$.
By Section~\ref{subsec:six-zone},
\[
 \mb n_{b_i}=2^{1/3}\mb e_i,\qquad
 a:=1-\frac{|\mb n_1|}{|\mb n_{b_i}|}=1-\frac{\sqrt3}{2}.
\]
The four singleton normals all have length $|\mb n_1|$.
Multiplying the matrix defining $\varphi$ in \eqref{eq:phi-psi}
by this length gives the four singleton terms of $\adj B_\beta$
in \eqref{eq:adjB} and a fraction $1-a$ of each of the three
terms for cuts into pairs.

Define the diagonal matrix $Y$ by
$Y\mb e_i:=\sqrt{\gamma_{b_i}}\mb n_{b_i}$.  Then $YY^T$ is the
sum of the three terms for cuts into pairs in $\adj B_\beta$.
By \eqref{eq:rb} the Gram matrix of the columns of $Y$ with
respect to $B_\beta/d$ has the path probabilities on its diagonal.
\begin{equation}\label{eq:path-gram}
 P:=\frac1dY^TB_\beta Y,\qquad
 P_{ii}=\frac{\gamma_{b_i}}d\mb n_{b_i}^TB_\beta\mb n_{b_i}=p_i.
\end{equation}
Since $\adj B_\beta=dB_\beta^{-1}$ has determinant $d^2$, we obtain
\begin{equation}\label{eq:normalized-pair}
 \begin{aligned}
 |\mb n_1|^3\varphi
 &=\det(\adj B_\beta-aYY^T)
 =d^2\det\!\left(I_3-\frac ad B_\beta YY^T\right)\\
 &=d^2\det\!\left(I_3-\frac ad Y^TB_\beta Y\right)
 =d^2\det(I_3-aP).
 \end{aligned}
\end{equation}
In the second line we conjugated by the invertible diagonal matrix $Y^T$.

For $\psi$, the second formula in \eqref{eq:phi-psi} gives
\[
 C:=\sum_{b\in\F}\frac{|\mb n_1|}{|\mb n_b|}
     \frac{\gamma_b r_b}{d}\,
     \frac{\mb n_b\mb n_b^T}{|\mb n_b|^2},
 \qquad |\mb n_1|^3\psi=d^6\det C.
\]
Each singleton unit normal has squared coordinates $1/3$.
The four singleton probabilities sum to the expected number
of leaves of $J$.  This is $3q+2p$, since stars have three
leaves and paths have two.  The unit normals for the cuts into
pairs are the coordinate vectors.  Hence $C$ and $I_3-aP$ have
the same mean diagonal entry,
\begin{equation}\label{eq:common-mean}
 z:=\frac{3q+2p}{3}=1-\frac p3,\qquad
 C_{ii}=z+\frac{\sqrt3}{2}p_i,\qquad
 \frac{\tr C}{3}=\frac{\tr(I_3-aP)}3=1-\frac{ap}{3}.
\end{equation}

For equal weights, four of the sixteen equiprobable trees contribute
to each $p_i$, so $p_i=1/4$ and $p=3/4$.  The matrix $P$ is diagonal
since $B_\beta$ is scalar and $Y$ is diagonal.  In $C$ the four
singleton terms have equal coefficients, and their off-diagonal
entries cancel by the coordinates in Section~\ref{subsec:six-zone}.  Hence
\[
 P=\tfrac14 I_3,\qquad C=(1-a/4)I_3.
\]
The common mean is $1-a/4=\kappa^{1/3}|\mb n_1|$ by
\eqref{eq:Arch} and \eqref{eq:kappa}.
For all positive weights the formula for $\psi$ therefore gives
\begin{equation}\label{eq:tree-target}
 |\mb n_1|^3\bigl(\kappa^2\psi\bigr)^{1/3}
 =d^2(1-a/4)^2(\det C)^{1/3}.
\end{equation}
By \eqref{eq:normalized-pair} and \eqref{eq:tree-target}, the common
factor $d^2$ cancels.  It remains to bound $\det(I_3-aP)$ from
below in terms of $\det C$.
Hadamard's inequality bounds $\det C$ by the product of its
diagonal entries.  For $\det(I_3-aP)$ we also need to control
the off-diagonal entries of $P$.  Put $\theta:=\sum_{1\le j<k\le3}P_{jk}^2$.

\begingroup
\theoremstyle{plain}
\newtheorem*{pathlemma}{Lemma}
\begin{pathlemma}[The four stars]
For the weighted spanning trees of $\K_4$,
\begin{equation}\label{eq:stars-control}
 p_1p_2p_3+\frac q3\theta\le\frac{q^2}{4},
 \qquad \theta\le\frac{3q^2}{4}.
\end{equation}
\end{pathlemma}

\begin{proof}
We use a singular matrix with the same diagonal as $P$ to obtain
an identity for $p_1p_2p_3$.  Define the symmetric matrix $L$ by
\[
 L_{ii}:=p_i,\qquad
 L_{jk}:=-\frac{\sqrt{\gamma_{b_j}\gamma_{b_k}}}{d}
          \sum_e\beta_e\quad(j\ne k),
\]
where the sum is over the two edges of $\K_4$ crossing both
$b_j$ and $b_k$.

Multiply row $i$ and column $i$ of $L$ by $\sqrt{d/\gamma_{b_i}}$
for each $i$.  This gives the weighted Laplacian matrix of the
triangle with vertices $b_1,b_2,b_3$.
Give side $b_jb_k$ the weight $\sum_e\beta_e$ in the definition of
$L_{jk}$.  The off-diagonal entries of the scaled matrix are the
negatives of these weights.  For the Laplacian, the diagonal entry
at each vertex must be the sum of the incident side weights.

Of the three cuts $b_1,b_2,b_3$, exactly one puts the endpoints of
a given edge of $\K_4$ in the same part.  Thus each edge crosses
exactly two of these cuts.  For example, $12$ crosses $b_2$ and
$b_3$.  It follows that the two sides incident to $b_i$ have
total weight $r_{b_i}$, the new diagonal entry.
The scaled matrix has zero row sums and is therefore singular.
Since the scaling is invertible, $\det L=0$.
Expanding and using $L_{jk}<0$ for $j\ne k$ gives
\begin{equation}\label{eq:triangle-relation}
 p_1p_2p_3=p_1L_{23}^2+p_2L_{13}^2+p_3L_{12}^2
             +2|L_{12}L_{13}L_{23}|.
\end{equation}

We now compare the off-diagonal entries of $L$ and $P$.
Only the edges $12$ and $34$ of $\K_4$ cross both $b_2$ and $b_3$.
By \eqref{eq:zone-vector} and \eqref{eq:bond-normal}, the two
cut normals have the same pairing with $\mb w_{12}$ and opposite
pairings with $\mb w_{34}$.  Thus \eqref{eq:Bbeta} and \eqref{eq:path-gram} give
\[
 -L_{23}=\frac{\sqrt{\gamma_{b_2}\gamma_{b_3}}}{d}(\beta_{12}+\beta_{34}),
 \qquad
 P_{23}=\frac{\sqrt{\gamma_{b_2}\gamma_{b_3}}}{d}(\beta_{12}-\beta_{34}).
\]
The stars centered at $1$ and $2$ share the edge $12$.  By
\eqref{eq:three-gamma},
\[
 \sqrt{\Pr(\text{star at }1)\Pr(\text{star at }2)}
 =\frac{\beta_{12}}d\sqrt{\beta_{13}\beta_{14}\beta_{23}\beta_{24}}
 =\frac{\beta_{12}}d\sqrt{\gamma_{b_2}\gamma_{b_3}}.
\]
For centers $3$ and $4$, the factor $\beta_{12}$ becomes $\beta_{34}$.
Thus $-L_{23}$ is the sum of the two geometric means and $P_{23}$
is their difference.  The arithmetic--geometric mean inequality
gives $|L_{23}|\le q/2$.  Pairing the centers according to $b_2$ and $b_3$ gives the same
bound for $|L_{13}|$ and $|L_{12}|$, respectively.

In $L_{23}^2+P_{23}^2$ the cross terms cancel.  What remains is
twice the sum of the products of the star probabilities for
the pairs $12$ and $34$.  The three cuts into pairs account
for each pair of star centers once.  Thus
\begin{equation}\label{eq:star-pairs}
 \begin{aligned}
 \sum_{1\le j<k\le3}L_{jk}^2+\theta
 &=2\sum_{1\le i<j\le4}\Pr(\text{star at }i)\Pr(\text{star at }j)\\
 &=q^2-\sum_{i=1}^4\Pr(\text{star at }i)^2
 \le\frac{3q^2}{4}.
 \end{aligned}
\end{equation}
For the last step in \eqref{eq:star-pairs} we use the Cauchy--Schwarz inequality
\[
 q^2=\left(\sum_{i=1}^4\Pr(\text{star at }i)\right)^2
 \le 4\sum_{i=1}^4\Pr(\text{star at }i)^2.
\]
This proves the second bound in \eqref{eq:stars-control}.  For the
product in \eqref{eq:triangle-relation}, we have
\[
 2|L_{12}L_{13}L_{23}|
 \le |L_{23}|(L_{12}^2+L_{13}^2)
 \le \frac q2(L_{12}^2+L_{13}^2).
\]
Average over the three cyclic permutations of $(1,2,3)$.
Each square occurs twice, so
\[
 2|L_{12}L_{13}L_{23}|\le\frac q3\sum_{j<k}L_{jk}^2.
\]
Using $|L_{jk}|\le q/2$ in the three remaining terms of
\eqref{eq:triangle-relation} and applying \eqref{eq:star-pairs}, we obtain
\[
 p_1p_2p_3+\frac q3\theta
 \le\frac{pq^2}4+\frac q3\left(\sum_{j<k}L_{jk}^2+\theta\right)
 \le\frac{pq^2}4+\frac{q^3}4=\frac{q^2}4.\qedhere
\]
\end{proof}

When $p>3/4$, the common mean in \eqref{eq:common-mean} falls below
$1-a/4$.  In this case \eqref{eq:stars-control} gives
\[
 p_1p_2p_3\le\frac{q^2}4<\frac1{64}<\left(\frac p3\right)^3,
\]
so the $p_i$ cannot all be equal.  The deviations from the mean
are $(\sqrt3/2)(p_i-p/3)$ on the diagonal of $C$ and $-a(p_i-p/3)$
on that of $I_3-aP$.  The greater spread for $C$ compensates for
the drop in the mean and the effect of the off-diagonal entries of $P$.

\begin{pathlemma}[Scalar comparison]
For positive edge weights on $\K_4$, the matrices $P$ and $C$ satisfy
\[
 \det(I_3-aP)\ge (1-a/4)^2(\det C)^{1/3}.
\]
\end{pathlemma}

\begin{proof}
Since $p_i,\theta\ge0$, $p\le1$ and \eqref{eq:stars-control} holds,
Appendix~\ref{app:scalar-comparison} gives
\begin{equation}\label{eq:scalar-comparison}
 \prod_{i=1}^3(1-ap_i)-a^2\theta
 \ge \left(1-\frac a4\right)^2
     \left(\prod_{i=1}^3\left(z+\frac{\sqrt3}{2}p_i\right)\right)^{1/3}.
\end{equation}
Since $P$ is a Gram matrix and $C$ is a positive sum of orthogonal
projections, Hadamard's inequality gives $\det P\le p_1p_2p_3$
and $\det C\le\prod_i C_{ii}$.

In $\det(I_3-aP)$, choosing columns $j,k$ from $-aP$ and the
remaining column from $I_3$ contributes $a^2(p_jp_k-P_{jk}^2)$.
Thus by \eqref{eq:scalar-comparison} and \eqref{eq:common-mean},
\begin{align*}
 \det(I_3-aP)
 &=\prod_i(1-ap_i)-a^2\theta+a^3(p_1p_2p_3-\det P)\\
 &\ge\prod_i(1-ap_i)-a^2\theta\\
 &\ge(1-a/4)^2\left(\prod_i C_{ii}\right)^{1/3}
 \ge(1-a/4)^2(\det C)^{1/3}.\qedhere
\end{align*}
\end{proof}
\endgroup

\begin{proof}[Proof of Proposition~\ref{prop:tree-comparison}]
For positive weights the scalar comparison lemma gives
$\varphi\ge(\kappa^2\psi)^{1/3}$ by \eqref{eq:normalized-pair} and
\eqref{eq:tree-target}.  Cubing gives \eqref{eq:direct-zone-weight},
which extends to nonnegative weights by continuity.
\end{proof}

\subsection{The truncated-octahedral case}

\begin{theorem}[truncated-octahedral case]\label{thm:main}
For every positive zone vector $\beta$ and every $M\in\SL(3,\R)$,
\[
 \iota_3(\Z(\beta,M))\ge\frac{3(1+2\sqrt3)}{4^{2/3}}.
\]
Equality holds if and only if all six weights are equal and
$M\in\SO(3)$.
\end{theorem}

\begin{proof}
Since $\beta>0$, we have $d,\varphi,\psi>0$.  The affine
estimate \eqref{eq:surface-detH}, the averaging inequality
\eqref{eq:detH-ac} and the tree comparison \eqref{eq:direct-zone-weight}
give, in order,
\begin{equation}\label{eq:chain}
 \area(\partial\Z(\beta,M))
 \ge6(\det H_\beta)^{1/3}
 \ge6d^{2/3}\left(\frac{\varphi^3}{\psi}\right)^{1/6}
 \ge6\kappa^{1/3}d^{2/3}.
\end{equation}
Since $d=\vol_3(\Z(\beta,M))$, this is the asserted bound.
If equality holds, the first two inequalities in \eqref{eq:chain}
must already be equalities.  Together they give the bound in
Theorem~\ref{thm:graphical}, so all six weights are equal and $M$
is orthogonal.  Conversely, these conditions give a scaled and
rotated copy of $\Z_{\mathrm p,3}$, which attains the bound
by \eqref{eq:kappa}.
\end{proof}

\subsection{The two dodecahedral cases}

\begin{corollary}\label{cor:dodecahedra}
Every rhombic-dodecahedral parallelohedron satisfies
\[
 \iota_3(\Z)\ge3\cdot2^{5/6},
\]
with equality exactly for Kepler's regular rhombic dodecahedron.
Every genuine elongated dodecahedron satisfies the strict inequality
$\iota_3(\Z)>3\cdot2^{5/6}$.  The constant is sharp on the closure of
this class.
\end{corollary}

\begin{proof}
After relabelling the vertices of $\K_4$, the six zone weights satisfy
\[
 \beta_{34}=0,\qquad \beta_{12}\ge0,\qquad
 \beta_{13},\beta_{14},\beta_{23},\beta_{24}>0,
\]
with $\beta_{12}=0$ for the rhombic class and $\beta_{12}>0$ for the
elongated class \cite[\S2.1]{Langi2022}.
The four edges common to both classes form the cycle $1,3,2,4,1$
in $\K_4$.  The elongated class has the additional edge $12$.
Orient the cycle in the indicated order and put
\[
 (\mb u_1,\mb u_2,\mb u_3,\mb u_4)
 =(M\mb w_{13},-M\mb w_{23},M\mb w_{24},-M\mb w_{14}).
\]
The corresponding zone weights are
$(\beta_{13},\beta_{23},\beta_{24},\beta_{14})$.
By \eqref{eq:zone-vector} the four vectors sum to zero, and
$M\mb w_{12}=\mb u_1+\mb u_2$.  Every three edges of the cycle
form a spanning tree, so their vectors have absolute determinant
one by the proof of Proposition~\ref{prop:tree-cut} and $\det M=1$.
Thus the four vectors form a balanced frame.  The additional
direction is $\mb u_S$ for $S=\{1,2\}$.  The rhombic case now follows from
Theorem~\ref{thm:rhombic} and the elongated case from
Theorem~\ref{thm:elongated} with $t=\beta_{12}$.
Both give the constant $2c_3=3\cdot2^{5/6}$ and the stated
equality and sharpness conclusions.
\end{proof}

\subsection{Prisms}
\label{subsec:prism-cases}

The two remaining Fedorov classes are prisms over centrally symmetric
polygons.  A parallelepiped is a prism over a parallelogram.
For the hexagonal-prism type the six-zone description
\cite[\S2.1]{Langi2022} leaves, after relabelling, the edges
$12,13,23,14$.  The first three directions are coplanar since
$\mb w_{13}=\mb w_{12}+\mb w_{23}$, and the last is transverse
since $12,23,14$ form a spanning tree of $\K_4$.  Their segments therefore sum to
a centrally symmetric planar hexagon plus a transverse interval.

Steiner solved the prism problem~\cite{Steiner1842}.  P\'olya treats
the right-prism optimization and the comparison with oblique
prisms~\cite[pp.~138--140]{polya1990mathematics}.  See also Fejes
T\'oth's discussion of Steiner's optimality
condition~\cite[p.~134]{toth2023lagerungen}.  The isoperimetric
inequality for polygons goes back to Zenodorus
\cite{FejesToth1964}.

\begin{samepage}
\begin{lemma}[sharp inequality for polygonal prisms]
\label{lem:polygonal-prism}
Let $\Z_0$ be a convex $m$-gon in a plane in $\R^3$, and let
$\Z=\Z_0+[-\mb u/2,\mb u/2]$ be a nondegenerate, possibly oblique
prism.  Then
\begin{equation}\label{eq:sharp-polygonal-prism}
 \iota_3(\Z)\ge6\left(\frac{m\tan(\pi/m)}4\right)^{1/3}.
\end{equation}
Equality holds if and only if the base is regular, the prism is
right, and its height is twice the inradius of the base.
\end{lemma}

\begin{proof}
Let $a$ and $p$ be the area and perimeter of the base $\Z_0$, and
let $h$ be the distance between the two base planes.  The altitude of each lateral parallelogram above its base edge is
at least the distance $h$ between these planes.  Its area is
therefore at least $h$ times the length of the base edge.
Consequently
\[
 \area(\partial\Z)\ge2a+hp,\qquad \vol_3(\Z)=ah.
\]
Equality for an individual lateral face requires the component of
$\mb u$ parallel to the base plane to be parallel to that base edge.
Equality for all lateral faces therefore requires this component to
vanish, since a nondegenerate polygon has nonparallel edges.  Thus
equality in the area estimate holds exactly when the prism is right.

Put $x:=hp/a$ and $a_m:=m\tan(\pi/m)$, the area of a regular
$m$-gon with inradius one.  The polygonal isoperimetric inequality
gives $p^2/a\ge4a_m$, with equality exactly for a regular $m$-gon.
Hence
\[
 \iota_3(\Z)
 \ge(2+x)x^{-2/3}\left(\frac{p^2}{a}\right)^{1/3}
 \ge(2+x)x^{-2/3}(4a_m)^{1/3}.
\]
The arithmetic--geometric mean inequality applied to $2,x/2,x/2$
gives $2+x\ge3(x^2/2)^{1/3}$, with equality exactly at $x=4$.
Substitution gives
$\iota_3(\Z)\ge6(a_m/4)^{1/3}$.
Equality requires a right prism, a regular base, and $hp=4a$.
For a regular polygon with inradius $r$, $a=rp/2$, so the last
condition is $h=2r$.  These conditions are also sufficient.
\end{proof}
\end{samepage}

\newpage
\begin{proposition}[two prism classes]
\label{prop:parallelepipeds-and-hexagonal-prisms}
The following sharp inequalities hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every parallelepiped $\Z$ satisfies
\begin{equation}\label{eq:parallelepiped-bound}
 \iota_3(\Z)\ge6.
\end{equation}
Equality holds if and only if $\Z$ is a cube.

\item Every parallelohedron $\Z$ of hexagonal-prism type satisfies
\begin{equation}\label{eq:hexagonal-prism-bound}
 \iota_3(\Z)\ge3\cdot2^{2/3}3^{1/6}.
\end{equation}
Equality holds if and only if $\Z$ is a right regular hexagonal prism
whose height is twice the inradius of its base.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:polygonal-prism} with $m=4$ and $m=6$.
For a square, twice the inradius is the side length, so the
optimal prism is a cube.  For $m=6$ use $\tan(\pi/6)=1/\sqrt3$.
\end{proof}

\subsection{Completion of the proof}
\label{sec:completion}

\begin{proof}[Proof of Theorem~\ref{thm:global-main}]
The isoperimetric quotient is invariant under similarities.
Fedorov's classification and the preceding results give the
following bounds for the five Fedorov types.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Fedorov type & bound for $\iota_3(\Z)$ & reference\\
\midrule
truncated octahedron & $\ge3(1+2\sqrt3)/4^{2/3}$ &
 Theorem~\ref{thm:main}\\
elongated dodecahedron & $>3\cdot2^{5/6}$ &
 Corollary~\ref{cor:dodecahedra}\\
rhombic dodecahedron & $\ge3\cdot2^{5/6}$ &
 Corollary~\ref{cor:dodecahedra}\\
hexagonal prism & $\ge3\cdot2^{2/3}3^{1/6}$ &
 Proposition~\ref{prop:parallelepipeds-and-hexagonal-prisms}\\
parallelepiped & $\ge6$ &
 Proposition~\ref{prop:parallelepipeds-and-hexagonal-prisms}\\
\bottomrule
\end{tabular}
\end{center}
To compare the first three bounds, divide by $3$ and cube.
The truncated octahedron gives the smaller constant, since
\[
 \left(\frac{1+2\sqrt3}{4^{2/3}}\right)^3
 =\frac{37+30\sqrt3}{16}<\frac{90}{16}
 <4\sqrt2=\bigl(2^{5/6}\bigr)^3.
\]
The two prism bounds are larger still.  After division by $3$,
the sixth powers of the bounds for the rhombic dodecahedron,
the hexagonal prism and the parallelepiped are $32$, $48$
and $64$, respectively.
Thus only the truncated octahedron can attain the minimum.
By Theorem~\ref{thm:main} equality holds precisely for the
Archimedean truncated octahedron up to similarity.
\end{proof}

\clearpage
\begingroup
\linespread{0.97}\selectfont
\setlength{\abovedisplayskip}{4pt}
\setlength{\belowdisplayskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\setlength{\jot}{2pt}
\appendix
\section{Weighted sum of squares for the scalar comparison}\label{app:scalar-comparison}

Let $p_1,p_2,p_3,\theta\ge0$ satisfy \eqref{eq:stars-control},
where $p:=p_1+p_2+p_3\le1$ and $q:=1-p$.
With $z:=1-p/3$ and $a:=1-\sqrt3/2$, put
\[
 f_1:=\prod_{i=1}^3(1-ap_i)-a^2\theta,\qquad
 f_2:=\prod_{i=1}^3\left(z+\frac{\sqrt3}{2}p_i\right).
\]
We prove \eqref{eq:scalar-comparison} by the identity
\begin{equation}\label{eq:weighted-squares}
 \frac{f_1^3-(1-a/4)^6f_2}{(1-a/4)^4}
 =s_0+\sum_{i=1}^5\lambda_i s_i.
\end{equation}

\noindent\emph{The nonnegative terms.}
Each $s_i$ is nonnegative by the given inequalities and the squares
below.  The first inequality in \eqref{eq:stars-control} is precisely
$s_1\ge0$.  The second, together with $0\le p_i\le p\le1$ and
$0<a<1/4$, gives the bounds needed for $s_0$,
\[
 \theta\le\frac{3q^2}4\le\frac34,\qquad
 1-\frac{ap}{3}\ge1-\frac a3>\frac23,\qquad
 f_1\ge(1-a)^3-\frac34a^2>0.
\]
Here $(i,j,k)$ runs over the cyclic permutations of $(1,2,3)$.
\[
\begin{aligned}
 s_0&:=\left(\frac{f_1}{(1-a/4)^2}-(1-ap/3)\right)^2
       \left(f_1+2(1-a/4)^2(1-ap/3)\right)\\
 &\quad+\left(q-\tfrac14\right)^2
     \left[\frac{8p}{9}\left(\frac{3q^2}{4}-\theta\right)
                       +\frac q6(p-q)^2\right]\ge0,\\
 s_1&:=\frac{q^2}{4}-p_1p_2p_3-\frac q3\theta\ge0,\\
 s_2&:=\sum\nolimits_{\rm cyc}(p_i-p_j)^2
       \left[\frac{q(1+p)}6+\frac{(p_i+p_j-p_k)^2}8
                              +\frac{p_ip_j}4\right]\ge0,\\
 s_3&:=\frac1{54}\sum\nolimits_{\rm cyc}(p_i-p_j)^2(p_i+p_j+7p_k)\ge0,\\
 s_4&:=\theta\ge0,\qquad
 s_5:=\left(q-\tfrac14\right)^2\ge0.
\end{aligned}
\]

\noindent\emph{The weights.}
The table defines the weights as homogeneous polynomials in $p,q$
of degrees $1,2,3,3,3$, respectively.  For example,
$\lambda_1:=((2214-135\sqrt3)p+(678-135\sqrt3)q)/1280$.
\par\smallskip
{\centering
\small
\setlength{\tabcolsep}{5.9pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Polynomial &\multicolumn{4}{c}{Coefficients in increasing powers of $q$}\\
\midrule
$1280\lambda_1$ & $2214-135\sqrt3$ & $678-135\sqrt3$ & & \\
$768\lambda_2$ & $392\sqrt3-358$ & $1908\sqrt3-2487$ & $2412\sqrt3-3681$ & \\
$15360\lambda_3$ & $10450\sqrt3-17998$ & $23650\sqrt3-28747$ & $64275-27750\sqrt3$ & $144864-81270\sqrt3$ \\
$11520\lambda_4$ & $4800\sqrt3-8240$ & $30315\sqrt3-52158$ & $59670\sqrt3-92124$ & $34155\sqrt3-58446$ \\
$25920\lambda_5$ & $10168-5590\sqrt3$ & $46332-26400\sqrt3$ & $76122-43425\sqrt3$ & $43578-24705\sqrt3$ \\
\bottomrule
\end{tabular}
\par}\smallskip
\noindent
Since $1.732<\sqrt3<1.733$, all coefficients are positive.
Thus $\lambda_i>0$ as $p,q\ge0$ and $p+q=1$.

Direct expansion with $p=p_1+p_2+p_3$ and $q=1-p$ verifies
\eqref{eq:weighted-squares}.  Its right side is nonnegative, so
$f_1^3\ge(1-a/4)^6f_2$.  Taking cube roots gives \eqref{eq:scalar-comparison}.

Equality forces $s_4=s_5=0$, so $\theta=0$ and $q=1/4$.
Since $q(1+p)>0$, $s_2=0$ now forces $p_1=p_2=p_3=1/4$.
Conversely, these values give equality.

\medskip
\noindent\emph{Remark.}  Simpler certificates for
\eqref{eq:scalar-comparison} may be possible.
\par\endgroup

\section*{Acknowledgments}

\subsection*{AI interactions}

L. Song obtained the proof of local minimality without machine
assistance and independently of the Cesaroni--Novaga preprint.
The authors subsequently made substantial use of GPT Sol and Astra
models in discovering the proofs and in drafting and revising the
manuscript.  The authors take full responsibility for correctness.

\subsection*{Human interactions}

L. Song owes a quiet debt to T. Hales for his support, encouragement, and advice throughout the years. L. Song would like to thank Dima Arinkin for teaching the representation theory essential to the symmetry reduction idea. This work is based on an honors thesis of L. Song, who would also like to thank Jason DeBlois, David Kinderlehrer, and Jonathan Rubin for taking the time to be on the thesis defense committee.

\subsection*{Funding}

This work was supported by an undergraduate travel grant from the American Mathematical Society.

\linespread{0.96}\small
\IfFileExists{trunc_oct_conj_bibliography.bib}{%
  \bibliographystyle{alpha}%
  \bibliography{trunc_oct_conj_bibliography}%
}{%

}

\end{document}